\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=155mm,textheight=246mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype,xcolor,tikz}
\definecolor{ink}{RGB}{24,56,86}
\usepackage[colorlinks,allcolors=ink,hypertexnames=false,
  pdftitle={Convergence of higher asymptotic cohomology},pdfauthor={}]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathcal F}
\newcommand{\EE}{\mathcal E}
\newcommand{\II}{\mathcal I}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\red}{\mathrm{red}}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\rk}{rk}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\wh}{\widehat h}
\ExplSyntaxOn
\seq_new:N \l__period_f_seq
\seq_new:N \l__period_g_seq
\int_new:N \l__period_power_int
\tl_new:N \l__period_x_tl
\tl_new:N \l__period_x_points_tl
\tl_new:N \l__period_y_points_tl
\cs_new_protected:Npn \PeriodSamples
  {
    \seq_set_from_clist:Nn \l__period_f_seq { 0 }
    \seq_set_from_clist:Nn \l__period_g_seq { 0 }
    \int_set:Nn \l__period_power_int { 1 }
    \int_while_do:nn { \l__period_power_int <= 512 }
      {
        \int_step_inline:nnn { 0 } { \int_min:nn
            { \l__period_power_int - 1 } { 512 - \l__period_power_int } }
          {
            \seq_put_right:Nx \l__period_f_seq
              { \fp_eval:n { 3 * \seq_item:Nn \l__period_f_seq { ##1 + 1 }
                + ##1 * \l__period_power_int * (\l__period_power_int - ##1) / 2 } }
            \seq_put_right:Nx \l__period_g_seq
              { \fp_eval:n { 3 * \seq_item:Nn \l__period_g_seq { ##1 + 1 }
                + (##1 * (\l__period_power_int - ##1) / 2)^2 } }
          }
        \int_set:Nn \l__period_power_int { 2 * \l__period_power_int }
      }
    \tl_clear:N \l__period_x_points_tl
    \tl_clear:N \l__period_y_points_tl
    \int_step_inline:nnn { 256 } { 512 }
      {
        \tl_set:Nx \l__period_x_tl { \fp_eval:n { round(ln(##1 / 256) / ln(2), 6) } }
        \tl_put_right:Nx \l__period_x_points_tl
          { (\l__period_x_tl,\fp_eval:n { round(20 *
              \seq_item:Nn \l__period_f_seq { ##1 + 1 } / ##1^3, 6) }) ~ }
        \tl_put_right:Nx \l__period_y_points_tl
          { (\l__period_x_tl,\fp_eval:n { round(250 *
              \seq_item:Nn \l__period_g_seq { ##1 + 1 } / ##1^4, 6) }) ~ }
      }
    \cs_set:Npx \Xpoints { \l__period_x_points_tl }
    \cs_set:Npx \Ypoints { \l__period_y_points_tl }
  }
\ExplSyntaxOff

\title{Convergence and Periodicity of Asymptotic Cohomology}
\author{David Fernandez-Caballero}
\date{2 January 2027}

\begin{document}
{\fontencoding{OT1}\footnotesize\selectfont}

\begin{abstract}
Let \(L\) be a line bundle on a projective variety \(X\) of
dimension \(d\). We prove that in characteristic zero the sequence
\(h^i(X,mL)/m^d\) converges in every degree. In characteristic
\(p>0\) it differs by \(O(1/m)\) from a Lipschitz periodic function
of \(\log_p m\). This function can be nonconstant even for a big
line bundle on a smooth Fano fourfold. The proof in both
characteristics rests on a uniform Frobenius estimate. For
sections we obtain \(h^0(X,mL)=m^d\vol(L)/d!+O(m^{d-1})\) over
any field. The results extend to coherent sheaves on proper schemes.
\end{abstract}

\maketitle

\section{Introduction}

Let \(X\) be a projective variety of dimension \(d\) over a field,
and let \(L\) be a line bundle on \(X\). Following K\"uronya
\cite{K}, we define the asymptotic cohomological functions by
\[
  \wh^{\,i}(X,L)=\limsup_{m\to\infty}
                  \frac{h^i(X,mL)}{m^d/d!}.
\]
In degree zero this is the volume of \(L\), and the limsup is a
limit. Whether the same holds in higher degrees was already
noted as open in \cite[p.~1481]{K} and \cite[\S4]{ELMNP}.

Multiplication of sections, which is central to the theory of
volumes, has no analogue in a fixed positive cohomological degree.
On a smooth surface one can appeal to the Euler characteristic,
since the volume theorem and duality give the two end terms
\cite[\S3]{K}. On a smooth threefold the same argument gives the
leading term of \(h^1(X,mL)-h^2(X,mL)\). Can the two terms oscillate
together?

\pdfbookmark[2]{Theorem A. Convergence in characteristic zero}{thmA}
\begin{main}\label{zero}
Let \(X\) be a projective variety of dimension \(d\) over a field
of characteristic zero. For every line bundle \(L\) on \(X\) and
every \(i\),
\[
       \wh^{\,i}(X,L)=\lim_{m\to\infty}
                        \frac{h^i(X,mL)}{m^d/d!}.
\]

Moreover, there is a constant \(C\) depending only on \(X\) and
\(L\) such that
\[
       h^i(X,mL)\ge \frac{m^d}{d!}\wh^{\,i}(X,L)-C m^{d-1}
\]
for every \(m\ge1\).
\end{main}

The proof is given in \S\ref{frobenius}.

For smooth complex projective varieties the limit was stated by
Demailly \cite[Proposition~1.7]{Dem} and again in \cite[p.~124]{AG}.
As Burr observed \cite[p.~531, footnote~1]{Burr}, a proof was
missing. The comparison in \cite[Theorem~1.8 and \S2.4]{Dem}
starts with a bundle and an exponent approximating the limsup
at one divisor class and perturbs the bundle at that exponent.
Interchanging the two classes gives the reverse comparison of
limsups. This leaves open the possibility of smaller values along
a different sequence of exponents. See also Demailly's later
formulation \cite[Proposition~84(a),(c)]{CIME}, which identifies
the divisorial limsups and asserts convergence in degree zero.

We shall compare the full limsup with the value at a
\emph{prescribed} exponent. More precisely,
\begin{equation}\label{test}
  \limsup_{m\to\infty}\frac{h^i(X,mL)}{m^d}
       \ \le\ \frac{h^i(X,kL)}{k^d}+\frac Ck
       \qquad\text{for every } k\ge1.
\end{equation}
One can then let \(k\) tend to infinity through a sequence realizing
the liminf.

\begin{samepage}
The comparison comes from positive characteristic. Suppose for
simplicity that \(X\) is geometrically integral. Consider a
suitable model and a geometric fibre \(X_s\) in characteristic
\(p\). If \(F\) is the \(e\)-fold Frobenius on \(X_s\) and
\(q=p^e\), the projection formula gives
\[
   h^i(X_s,qkL_s)=h^i\big(X_s,(F_*\OO_{X_s})(kL_s)\big).
\]
\end{samepage}
Replacing \(F_*\OO_{X_s}\) by a free sheaf of the same rank \(q^d\)
introduces an error of order \(q^d k^{d-1}\), uniformly in the
fibre and in \(q\). In other words,
\begin{equation}\label{basic}
  \left|\frac{h^i(X_s,qkL_s)}{(qk)^d}-\frac{h^i(X_s,kL_s)}{k^d}\right|
         \le \frac Ck .
\end{equation}

Fix \(k\). For every sufficiently large prime \(p\) there is a fibre
above \(p\) on which \(h^i(X_s,kL_s)=h^i(X,kL)\). At the exponent
\(pk\), semicontinuity gives \(h^i(X,pkL)\le h^i(X_s,pkL_s)\),
just the direction needed in \eqref{test}. Hence \eqref{basic}
gives the desired upper bound
at all these prime multiples of \(k\). The prime number theorem
allows one to choose \(pk\sim m\) for \emph{every} large \(m\),
and changing the exponent by \(o(m)\) costs \(o(m^d)\). The
exceptional primes may depend on \(k\), whereas the constant in
\eqref{basic} was fixed before choosing \(k\).

Totaro used varying primes in this way to propagate vanishing in
his proof of the equivalence of several forms of \(q\)-ampleness
\cite[Theorems~5.1 and~6.3, especially p.~745]{Totaro}. Here we
need to compare the dimensions even when the leading terms are
positive.

If the prime is fixed, \eqref{basic} still compares any two
terms of the normalized sequence along \(m=kp^e\). On each such
sequence \(\log_p m\) is constant modulo one. The limits fit
together to give a function on the circle.

\pdfbookmark[2]{Theorem B. Periodicity in positive characteristic}{thmB}
\begin{main}\label{pos}
Let \(X\) be a projective variety of dimension \(d\) over a field
of characteristic \(p>0\). For every line bundle \(L\) and every
\(i\) there is a Lipschitz function \(P_i\colon\RR/\ZZ\to\RR_{\ge0}\)
such that
\[
      h^i(X,mL)=m^d P_i(\log_p m)+O(m^{d-1}).
\]
In every positive characteristic \(P_1\) and \(P_2\) can be
nonconstant on a smooth projective threefold. They can also be
nonconstant for a big line bundle on a smooth Fano fourfold.
\end{main}

We deduce the asymptotic formula from Theorem~\ref{real}(ii) at
the beginning of \S\ref{examples} and establish the assertions on
oscillation in the examples that follow.

Even if \(m\) is confined to a fixed arithmetic progression,
\(\log_p m\) accumulates at every point of the circle. Indeed, for
each \(t\) we can take \(m=p^{e+t}+O(1)\) in that progression.
Thus on every such progression the set of limit points of
\(h^i(X,mL)/m^d\) is the whole interval \(P_i(\RR/\ZZ)\).
In particular \(\wh^{\,i}(X,L)=d!\max P_i\), whereas the powers of
Frobenius give just \(P_i(0)\) in our normalization. Replacing \(L\) by \(kL\)
translates the function by \(\log_p k\) and multiplies it by \(k^d\).
Taking the maximum loses the translation, which accounts for the
homogeneity of the limsup (cf.\ \cite[Proposition~2.7]{K}).

For toric divisors lattice point counts give limits in every
degree \cite[\S3]{HKP}. Yet oscillation occurs on the flag variety
of \(\mathrm{SL}_3\) and on a projective bundle over it. The
character formulas of Gao and Raicu \cite{GR} contain the calculation
for both examples. We give an elementary proof and derive functional
equations for the leading coefficients.

Theorem~\ref{real} yields the following extension of the convergence
assertion of Theorem~\ref{zero} (Corollary~\ref{properlimit}).
Let \(X\) be a proper scheme over a field of characteristic zero,
let \(\FF\) be a nonzero coherent sheaf on \(X\), and let \(L\)
be a line bundle on \(X\). Put \(d=\dim\Supp\FF\). Then for every
\(i\) the limit
\[
        \lim_{m\to\infty}
        \frac{h^i(X,\FF\otimes L^{\otimes m})}{m^d/d!}
\]
exists.

The periodicity assertion of Theorem~\ref{pos} extends in the same
generality to positive characteristic. In both characteristics
Theorem~\ref{real} also treats varying line bundles, describing the
dependence on the numerical class by locally Lipschitz functions
and giving error estimates uniform over all line bundles.

For sections we obtain a two-sided estimate over every field.
If \(X\) is a proper scheme of dimension \(d>0\) and \(L\) is a
line bundle on \(X\), then by Corollary~\ref{volume}
\[
        h^0(X,mL)=\frac{\vol(L)}{d!}\,m^d+O(m^{d-1}).
\]
In top degree the same estimate holds with \(\vol(-L)\) in place
of \(\vol(L)\). In characteristic zero we do not in general obtain
an upper bound of order \(m^{d-1}\) for
\(h^i(X,mL)-\frac{m^d}{d!}\wh^{\,i}(X,L)\) when \(0<i<d\).

The uniform Frobenius estimate of \S\ref{frobenius} gives convergence
in characteristic zero and limits along powers of \(p\) in
characteristic \(p\). In \S\ref{numerical} we extend these limits
to real numerical classes on projective varieties and obtain the
upper bound in degree zero by multiplying sections. To pass to
proper schemes in \S\ref{proper} we use a construction of Li
\cite{Li} to express the leading terms as sums over components
weighted by the generic lengths of the sheaf. In \S\ref{examples}
scaling by \(p\) gives periodicity, and the incidence variety
supplies both examples of oscillation.

\medskip
\noindent\textbf{Use of AI:} While working on a separate project, 
the author wondered whether the limsup defining the asymptotic cohomological 
functions of a complex projective variety is actually a limit, without being 
aware at the time that this question had been left open in the literature. 
GPT-6.2 Astra produced a proof in characteristic zero using reduction modulo 
varying primes. The use of Frobenius in this proof prompted the author to 
wonder what happens in positive characteristic. Further work with the model 
led to the periodicity theorem and the investigation of examples of nonconvergence. 
The proofs and the entire text of this draft were generated primarily 
by GPT-6.2/6.3 Astra. The author claims no credit for the mathematical results.

\section{Frobenius and convergence in characteristic zero}\label{frobenius}

To prove Theorem~\ref{zero} we apply Frobenius once in each of
many characteristics. For Theorem~\ref{pos} we iterate it in a
single characteristic. Proposition~\ref{frob} gives one error
bound for both arguments.

A variety is integral. We write \(\FF(D)=\FF\otimes\OO_X(D)\)
and take dimensions over the ground field. We work first with a
projective variety \(X\) of dimension \(d>0\) over an algebraically
closed field. For line bundles \(L_1,\ldots,L_s\) on \(X\) put
\[
  D(n)=n_1L_1+\cdots+n_sL_s,\qquad |n|=\sum_j|n_j|
  \quad(n\in\ZZ^s).
\]
In a family these symbols refer to the geometric fibre under
consideration.

\begin{prop}\label{frob}
Let \(\mathcal X\to S\) be flat and projective over a noetherian
base, with geometrically integral fibres of dimension \(d\).
Suppose the \(L_j\) on \(\mathcal X\) are differences of relatively
very ample line bundles. On every geometric fibre \(X\) of positive
characteristic \(p\), for all \(n\in\ZZ^s\) and \(q=p^e\), \(e\ge1\),
\begin{equation}\label{dilation}
  \left|\frac{h^i(X,qD(n))}{q^d}-h^i(X,D(n))\right|
           \le C(1+|n|)^{d-1}.
\end{equation}
The constant \(C\) depends only on the family and the chosen
line bundles. It is independent of the fibre, \(p\), \(e\),
\(n\) and \(i\).
\end{prop}

We compare sheaves of the same generic rank, as in Monsky's proof
of the existence of Hilbert--Kunz multiplicity \cite[\S1]{Monsky}.
In her work on Hilbert--Kunz density functions, Trivedi compares
a Frobenius pushforward with a sum of negative twists and obtains
estimates uniform in the characteristic \cite[Lemmas~2.6--2.7,
Proposition~2.11 and Theorem~1.1(1)]{Trivedi}.
Here we can control the error in
every cohomological degree by testing a finite list of twists.
We use a form of the familiar restriction estimates of
\cite{K,Dem,BGJK}.

\begin{lem}\label{cut}
Fix a finite collection of very ample line bundles on a projective
scheme over an infinite field. Let \(\EE\) be a coherent sheaf
with support of dimension at most \(r\). Suppose
\[
       h^i(\EE(-A_1-\cdots-A_j))\le M
          \qquad(0\le j\le r)
\]
for all \(i\) and all choices from the collection, with repetition.
If \(T\) is a sum of \(l\) members with either sign, then
\(h^i(\EE(T))\le C_r M(1+l)^r\). For \(r>0\) a further signed
summand changes this dimension by at most \(C_r M(1+l)^{r-1}\).
The constant \(C_r\) depends only on \(r\).
\end{lem}

\begin{proof}
Twisting has no effect in dimension zero. Otherwise, for each
\(A\) in the collection choose a section avoiding the associated
points of \(\EE\). In
\[
       0\longrightarrow\EE(-A)\longrightarrow\EE
                          \longrightarrow\EE_A\longrightarrow0
\]
the quotient satisfies the hypotheses with \(r-1\) and \(2M\).
The change between \(U-A\) and \(U\) is bounded by the sum of
\(h^{i-1}(\EE_A(U))\) and \(h^i(\EE_A(U))\). Induction gives
the bound for one step, and summation gives the other bound.
\end{proof}

Apply the lemma to the structure sheaf, using the very ample bundles
expressing the \(L_j\) and a fixed relatively very ample \(H\).
The finitely many initial dimensions are bounded on \(S\) by
semicontinuity. In particular
\begin{align}
  h^i(X,D(n))&\le C(1+|n|)^d,\label{growth}\\
  |h^i(X,D(n))-h^i(X,D(n'))|&\le C |n-n'|(1+|n|+|n'|)^{d-1}.\label{change}
\end{align}
We can include any fixed number of further bundles in this argument.

For the comparison with a free sheaf of the same rank in fixed
divisor directions, see \cite[Lemma~3.2.1]{BGJK}. Here we need
to keep track of the dependence of the error on the sheaf.
Suppose that \(\EE\) is a coherent sheaf on a fibre and
that \(\EE(cH)\) is generated by its sections for a fixed \(c\).
Choose \(b=\rk\EE\) of them independent at the generic point. Since
the source is torsion-free, this gives an exact sequence
\begin{equation}\label{rankseq}
  0\longrightarrow\OO_X(-cH)^{\oplus b}\longrightarrow
     \EE\longrightarrow\QQ\longrightarrow0,
       \qquad\dim\Supp\QQ\le d-1 .
\end{equation}
Let \(M\) bound \(b\) and all \(h^i(\EE(T))\) for the initial
twists \(T\) of Lemma~\ref{cut} with \(r=d-1\). Then
\begin{equation}\label{rank}
     h^i(X,\EE(D(n)))=b\,h^i(X,D(n))+O\big(M(1+|n|)^{d-1}\big).
\end{equation}
Indeed, \(h^i(\QQ(T))\le h^i(\EE(T))+b\,h^{i+1}(T-cH)=O(M)\)
at those twists. The lemma now bounds the two adjacent cohomology
groups of \(\QQ(D(n))\), and \eqref{change} removes the twist
\(-cH\) from the first term of \eqref{rankseq}. The constant in
\eqref{rank} depends only on the family, the chosen bundles and \(c\).

\begin{proof}[Proof of Proposition~\ref{frob}]
Take \(\EE=F_*\OO_X\), where \(F\) is the \(e\)-fold absolute
Frobenius of a geometric fibre in characteristic \(p\). This is
a finite map of degree \(q^d\). Indeed the ground field is perfect,
and comparison with a rational subfield over which the function
field \(K\) is finite gives \([K:K^q]=q^d\).
By the projection formula
\[
                 h^i(X,\EE(T))=h^i(X,qT)
\]
for any line bundle \(T\), since twisting scalars by Frobenius
preserves dimensions. Thus \eqref{growth}, applied to the very
ample bundles themselves, gives \(M=Cq^d\) in \eqref{rank}.

It remains to fix \(c\). The structure sheaves of the fibres have
a common bound for Castelnuovo--Mumford regularity with respect
to \(H\). Indeed the opens defined by successive regularity bounds
are increasing by persistence and cover \(S\) by Serre vanishing.
We can therefore take \(c>d\) large enough that
\[
           H^i(X,q(c-i)H)=0 \qquad (1\le i\le d)
\]
for all the fibres and all \(q\ge1\). These are the vanishings for
\(0\)-regularity of \(\EE(cH)\), so it is generated by its sections.
Now \eqref{rank} divided by \(q^d\) gives \eqref{dilation}.
\end{proof}

\subsection*{Varying the prime}
Let the ground field have characteristic zero. We claim that there
is a constant \(C\) such that for each \(n\in\ZZ^s\) and every
prime \(p>p_0(n)\),
\begin{equation}\label{special}
      p^{-d}h^i(X,pD(n))\le h^i(X,D(n))+C(1+|n|)^{d-1}.
\end{equation}

Spread out \(X\) and the very ample bundles expressing the \(L_j\)
over an integral scheme \(S\) of finite type and dominant over
\(\Spec\ZZ\). After shrinking we have a family as in
Proposition~\ref{frob}, by generic flatness and geometric
integrality of the generic fibre \cite[IV$_3$, 9.7.7]{EGA}.
This fixes the constant in \eqref{dilation}. Dimensions over
the original field are the generic dimensions.

Now fix \(n\). The open set on which all the cohomology dimensions
at \(D(n)\) take their generic values maps onto a constructible
subset of \(\Spec\ZZ\) containing its generic point. For every
sufficiently large prime \(p\) choose a geometric point \(s\) of
this open above \(p\). Write \(D_s(n)\) for the corresponding
bundle on \(X_s\). By semicontinuity and \eqref{dilation},
\[
\begin{aligned}
   p^{-d}h^i(X,pD(n))
     &\le p^{-d}h^i(X_s,pD_s(n))\\
     &\le h^i(X_s,D_s(n))+C(1+|n|)^{d-1}\\
     &= h^i(X,D(n))+C(1+|n|)^{d-1}.
\end{aligned}
\]
The open set was chosen for \(D(n)\) alone.

\pdfbookmark[2]{Proof of Theorem A}{proofA}
\begin{proof}[Proof of Theorem~\ref{zero}]
For a single bundle \(L\) take \(n=k\ge1\) and keep \(k\) fixed.
As \(m\to\infty\), the least prime \(p\ge m/k\)
satisfies \(p\sim m/k\) by the prime number theorem. Hence
\(p>p_0(k)\) eventually, and by \eqref{change},
\[
    |h^i(X,mL)-h^i(X,pkL)|\le C |m-pk|(1+m+pk)^{d-1}=o(m^d).
\]
Dividing \eqref{special} by \(k^d\) and using \(pk/m\to1\)
proves \eqref{test}. Multiplying \eqref{test} by \(k^d\) gives the
asserted lower bound. The sequence \(h^i(X,mL)/m^d\) is bounded
by \eqref{growth}. Letting \(k\) tend to infinity along a sequence
realizing its liminf proves convergence.

Over any field of characteristic zero, extension to an algebraic
closure preserves cohomology dimensions and gives a reduced scheme.
Its structure sheaf injects into the sum of those of its irreducible
components, with cokernel supported in smaller dimension.
By Lemma~\ref{cut} the component estimates therefore add with
an error of \(O(m^{d-1})\). This proves Theorem~\ref{zero} in
general, the case \(d=0\) being immediate.
\end{proof}

Returning to the algebraically closed case and a list of bundles,
we can now let \(p\to\infty\) in \eqref{special} to obtain
\begin{equation}\label{oneway}
     \lim_{m\to\infty}\frac{h^i(X,mD(n))}{m^d}
             \le h^i(X,D(n))+C(1+|n|)^{d-1}
             \qquad(n\in\ZZ^s).
\end{equation}

The same argument gives \eqref{special} and \eqref{oneway} with
each \(h^i(X,D)\) replaced by
\[
             \sum_{j=0}^i(-1)^{i-j}h^j(X,D).
\]
For each fixed twist these sums are upper semicontinuous on \(S\).
Indeed, locally on \(S\) we can compute fibre cohomology by a finite
complex of locally free modules starting in degree zero
\cite[Tag~0A1H]{Stacks}. The sum above
is the corresponding alternating sum of their ranks less the rank
of the outgoing differential in degree \(i\). This last rank is
lower semicontinuous. On the special fibre we can sum the absolute
errors in \eqref{dilation}. Finally, the limit in \eqref{oneway}
exists by convergence in each degree.

\subsection*{Keeping the prime fixed}
In characteristic \(p\) we have both sides of \eqref{dilation}
and we may take \(q\) to be any power of \(p\). In particular,
if \(f>e\ge0\), applying it at \(p^e n\) with \(q=p^{f-e}\) gives
\begin{equation}\label{cauchy}
  \left|p^{-fd}h^i(X,p^fD(n))-p^{-ed}h^i(X,p^eD(n))\right|
     \le C p^{-e}(p^{-e}+|n|)^{d-1}.
\end{equation}
Thus \(h^i(X,p^eD(n))/p^{ed}\) has a limit. Taking \(e=0\) and
letting \(f\) tend to infinity gives the two-sided estimate
\begin{equation}\label{twoway}
       \lim_{f\to\infty}\frac{h^i(X,p^fD(n))}{p^{fd}}
             =h^i(X,D(n))+O((1+|n|)^{d-1}).
\end{equation}
In the terminology of Brenner \cite[Remark~2.12]{Brenner} the
limit is a cohomological Frobenius volume.

\section{Numerical classes and the error term}\label{numerical}

For a proper scheme \(X\) over a field let \(N^1(X)\) be the group
of line bundles modulo numerical equivalence, tested by degrees on
integral curves over an algebraic closure. We write \([D]\) for
the class of \(D\) and put \(N^1(X)_{\RR}=N^1(X)\otimes_{\ZZ}\RR\).
The group \(N^1(X)\) is a lattice. Indeed,
over an algebraically closed field this follows from the theorem of
the base \cite[Lemma~2.8 and Theorem~7.4]{Base} and torsion-freeness
of the numerical quotient. In general our group is a subgroup of
the geometric one.

In characteristic \(p\) write \(m=p^e t\) with \(1\le t<p\).
Then \([mL]/p^e=t[L]\). To recover the asymptotics of all powers
of \(L\) from the Frobenius limits in \eqref{twoway}, we must
therefore allow the numerical class to vary along a real segment.
The following theorem describes the dependence on the numerical
class in both characteristics.

\begin{main}\label{real}
\pdfbookmark[2]{Theorem C. Numerical classes and uniform estimates}{thmC}%
Let \(X\) be a proper scheme over a field \(k\), and let \(\FF\)
be a nonzero coherent sheaf on \(X\) with \(d=\dim\Supp\FF>0\).
Fix a norm on \(N^1(X)_{\RR}\). For every \(0\le i\le d\) there
is a unique locally Lipschitz function
\(B_i\colon N^1(X)_{\RR}\to\RR_{\ge0}\) such that for any family
of line bundles \(D_R\) on \(X\),
\begin{equation}\label{direction}
     \frac{h^i(X,\FF(D_R))}{R^d}\longrightarrow B_i(x)
           \qquad\text{whenever }\ \frac{[D_R]}{R}\longrightarrow x ,
\end{equation}
where in characteristic zero \(R\to\infty\) is arbitrary and in
characteristic \(p>0\) we take \(R=p^e\), \(e\to\infty\).
The following estimates are uniform over all line bundles \(D\) on \(X\).
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item In characteristic zero \(B_i(tx)=t^dB_i(x)\) for every \(t>0\), and
\begin{equation}\label{lower}
           h^i(X,\FF(D))\ge B_i([D])-C(1+\norm{[D]})^{d-1}.
\end{equation}
The inequality also holds with \(h^i(X,\FF(D))\) and \(B_i([D])\)
replaced by their respective alternating sums through degree \(i\),
ending with positive sign.
\item In characteristic \(p>0\) one has \(B_i(px)=p^d B_i(x)\) and
\begin{equation}\label{both}
              h^i(X,\FF(D))=B_i([D])+O\big((1+\norm{[D]})^{d-1}\big).
\end{equation}
\item In either characteristic \(B_0\) and \(B_d\) are homogeneous
of degree \(d\) under all positive real dilations,
\(B_d(x)=B_0(-x)\), and \eqref{both} holds in these two degrees.
If \(d\le2\), full homogeneity and \eqref{both} hold in every degree.
\end{enumerate}
\end{main}

We prove the theorem below for the structure sheaf of a projective
variety over an algebraically closed field and complete the proof
in \S\ref{proper}.

\begin{cor}[Convergence on proper schemes in characteristic zero]\label{properlimit}
\pdfbookmark[2]{Corollary \theprop. Convergence on proper schemes in characteristic zero}{properlim}%
Let \(X\) be a proper scheme over a field of characteristic zero,
let \(\FF\) be a nonzero coherent sheaf on \(X\), and let \(L\)
be a line bundle on \(X\). Put \(d=\dim\Supp\FF\). Then for every
\(i\) the limit
\[
        \lim_{m\to\infty}
        \frac{h^i(X,\FF\otimes L^{\otimes m})}{m^d/d!}
\]
exists.
\end{cor}

\begin{proof}[Proof of Corollary~\ref{properlimit}]
For \(d>0\) and \(0\le i\le d\), take \(D_m=mL\) in
\eqref{direction}. The limit is \(d!\,B_i([L])\).
For \(i>d\) the cohomology vanishes, and for \(d=0\) the
dimensions are independent of \(m\), since \(\FF\) is carried
by a finite scheme.
\end{proof}

\begin{samepage}
For a projective variety \(X\) of positive dimension take
\(\FF=\OO_X\). In characteristic zero the corollary gives
\[
             B_i([L])=\frac{\wh^{\,i}(X,L)}{d!}.
\]
In characteristic \(p\), with \(P_i\) as in Theorem~\ref{pos},
\[
  B_i([L])=\lim_{e\to\infty}\frac{h^i(X,p^eL)}{p^{ed}}=P_i(0),
  \qquad
  \frac{\wh^{\,i}(X,L)}{d!}=\max_{t\in\RR/\ZZ}P_i(t).
\]
These two values can differ, as we shall see in \S\ref{examples}.
\end{samepage}

\subsection*{Proof of Theorem~\ref{real} for the structure sheaf}
Here \(X\) is a projective variety over an algebraically closed
field and \(\FF=\OO_X\).

Choose \(L_1,\ldots,L_s\) lifting a basis of \(N^1(X)\). An arbitrary
bundle of class \(n\in\ZZ^s\) is \(D(n)+P\) with \(P\) numerically
trivial. Such \(P\) form a bounded family \cite[Lemma~4.2]{Base}.
Consequently
\begin{equation}\label{repr}
    h^i(X,D(n)+P)=h^i(X,D(n))+O((1+|n|)^{d-1})
\end{equation}
uniformly in \(P\), by \eqref{rank}. We shall also need the following
slight extension. Suppose the sheaves \(\EE\) have filtrations
of bounded length whose factors belong to finitely many flat
families of coherent sheaves on \(X\) parametrized by schemes
of finite type. Then
\begin{equation}\label{bounded}
        h^i(X,\EE(D))=(\rk\EE)\,h^i(X,D)+O\big((1+\norm{[D]})^{d-1}\big)
\end{equation}
uniformly in \(\EE\) and \(D\). Indeed, in \eqref{rank} we can
choose common bounds for regularity and for the finitely many
initial dimensions of the factors, hence also of their extensions.
The ranks are bounded by the numbers of sections after the common
twist. To treat \(D=D(n)+P\), apply \eqref{rank} to \(\EE(P)\)
and use \eqref{repr}. Tensoring the factors with the bounded family
of numerically trivial bundles preserves the hypothesis, by taking
products of parameter spaces.

Identify \(N^1(X)_{\RR}\) with \(\RR^s\). For the values of \(R\)
in \eqref{direction} put
\[
         f_R(x)=R^{-d}h^i\big(X,D(\lfloor Rx\rfloor)\big),
\]
rounding in each coordinate. By \eqref{change},
\begin{equation}\label{modulus}
  |f_R(x)-f_R(y)|\le C (|x-y|+R^{-1})(|x|+|y|+R^{-1})^{d-1}.
\end{equation}
In characteristic zero the functions converge at every rational
point \(n/b\), \(b>0\). Indeed \(\lfloor Rn/b\rfloor\) differs
from \(\lfloor R/b\rfloor n\) by a bounded amount, and we have
proved convergence on the ray generated by \(D(n)\). In
characteristic \(p\) the same conclusion holds on \(\ZZ[1/p]^s\)
by a shift of the index in \eqref{cauchy}. In both cases
\eqref{modulus}, applied on a finite net in each compact set,
gives locally uniform convergence to a function \(B_i\) satisfying
\begin{equation}\label{lip}
       |B_i(x)-B_i(y)|\le C |x-y|(|x|+|y|)^{d-1}.
\end{equation}
Here the last factor is \(1\) if \(d=1\). This proves
\eqref{direction} by \eqref{repr} and also shows uniqueness.
Rescaling \(R\) gives the asserted homogeneity in characteristic
zero and the scaling by \(p\) in characteristic \(p\).
At lattice points \eqref{oneway} and \eqref{twoway} are exactly
the estimates \eqref{lower} and \eqref{both} for the chosen lifts.
Equation \eqref{repr} gives them for every representative.

In particular, for line bundles \(A_1,\ldots,A_l\) in characteristic
zero, one has locally uniformly in \(x\in\RR^l\)
\[
 \frac{h^i\big(X,\sum_j\lfloor Rx_j\rfloor A_j\big)}{R^d}
      \longrightarrow B_i\Big(\sum_j x_j[A_j]\Big).
\]
On a smooth complex projective variety this identifies Demailly's
divisorial asymptotic functions with \(d!B_i\) for the structure
sheaf. Every approximating sequence gives the same limit, also
for the truncated alternating sums. On any projective variety in
characteristic zero the Euler polynomial therefore gives
\(\sum_i(-1)^i\wh^{\,i}(X,L)=L^d\).

\subsection*{Sections and top cohomology}
For sections one can reverse the inequality in \eqref{lower} up to
an error of the same order. The essential point is that a fixed
ample twist permits comparison under every integral dilation.

\begin{lem}\label{sections}
Let \(X\) be a projective variety of dimension \(d>0\) over an
algebraically closed field, and let \(H\) be a very ample line
bundle on \(X\). For every line bundle \(D\) on \(X\) and every
positive integer \(k\),
\[
             k^d h^0(X,D)\le h^0(X,k(D+dH)).
\]
\end{lem}

\begin{proof}
Choose sections \(u,v_1,\ldots,v_d\) of \(H\) such that at a
smooth point \(u\) is a unit in a local trivialization and
\(v_1/u,\ldots,v_d/u\) form a regular system of parameters.
Expand sections of \(D\) in these parameters, using a local frame.
The expansion map is injective by integrality. Since \(H^0(X,D)\)
is finite-dimensional, truncation at a sufficiently high order
is still injective. By elimination, choose a basis \(s_\alpha\)
with distinct initial exponents \(\alpha\)
in degree-lexicographic order. The sections
\[
       s_\alpha^k u^{kd-|\beta|}v_1^{\beta_1}\cdots v_d^{\beta_d},
                   \qquad 0\le\beta_j<k ,
\]
have initial exponents \(k\alpha+\beta\) in the induced frame.
These are distinct by reduction modulo~\(k\).
\end{proof}

Taking \(k\to\infty\) as in \eqref{direction} gives
\[
      h^0(X,D)\le B_0([D]+d[H])\le B_0([D])+O\big((1+\norm{[D]})^{d-1}\big)
\]
by \eqref{lip}. Together with \eqref{lower} this proves the
two-sided estimate for sections in characteristic zero.

In characteristic \(p\), keep \(k\) fixed instead, apply the lemma
to \(D_R\) in \eqref{direction} and divide by \(R^d\). The fixed
twist disappears, giving
\[
               B_0(kx)\ge k^d B_0(x).
\]
Since equality holds for \(k=p\), the inequality holds for all
positive \(k\in\ZZ[1/p]\), hence for all real \(k>0\). Applying
it with \(1/k\) gives equality. In either characteristic,
homogeneity and the two-sided estimate for sections now give
\(B_0([L])=\vol(L)/d!\) for every line bundle \(L\).

Top-degree duality and \eqref{bounded} give
\[
       h^d(X,D)=h^0(X,\omega_X(-D))=h^0(X,-D)+O\big((1+\norm{[D]})^{d-1}\big).
\]
Indeed, if \(X\subset\PP^b\), the sheaves
\(\mathcal Ext^j_{\PP^b}(\OO_X,\omega_{\PP^b})\) vanish for
\(j<b-d\) by the grade bound. Thus in total degree \(b-d\)
only the sections of the first possible Ext sheaf contribute
to duality on \(\PP^b\), after twisting by \(-D\). This sheaf
\(\omega_X\) has rank one, with no Cohen--Macaulay assumption on
\(X\). This proves the assertions in degree \(d\). In dimension
two the Euler characteristic gives the remaining assertion, since
\(\chi(X,D(n))\) is a polynomial in \(n\) of degree at most two
and \eqref{repr} absorbs \(P\). Polynomiality follows, for instance,
by taking successive differences in very ample directions and
restricting to divisors. This proves Theorem~\ref{real} under
the present hypotheses.

Errors of order \(m^{d-1}\) can occur in two adjacent degrees at once.
On \(\PP^1\times\PP^1\times E\), with \(E\) an elliptic curve, pull
back \(L=\OO(1,-1)\) from the first two factors. Then
\(h^1(mL)=h^2(mL)=m^2-1\) for \(m\ge1\), although all the leading
coefficients vanish.

We record separately the estimate for complete linear series.

\begin{cor}[The error term in the volume formula]\label{volume}
Let \(X\) be a proper scheme of dimension \(d>0\) over a field.
For every line bundle \(L\) on \(X\),
\[
         h^0(X,mL)=\frac{\vol(L)}{d!}\,m^d+O(m^{d-1}).
\]
\end{cor}

By Theorem~\ref{real}(iii), proved in this generality in
\S\ref{proper}, \(h^0(X,mL)/m^d\) differs from a constant by
\(O(1/m)\). This constant is \(\vol(L)/d!\) by definition.

On proper schemes
Cutkosky \cite[Theorem~10.7]{Cut} proved convergence when the
nilradical has support of smaller dimension, and Li
\cite[Theorem~1.1]{Li} proved it in general. For uniform volume
approximation on a simplex of divisor classes with an \(o(m^d)\)
error see \cite[Proposition~3.5.1]{BGJK}.

For a big line bundle on a projective variety the upper bound
follows from Chen \cite[Theorem~1.1(b)--(c)]{Chen}, applied to
the \(m\)-th Veronese of the complete series. Yuan and Zhang
\cite[Theorem~1.1, p.~256]{YZ} give it explicitly for every
line bundle on a geometrically integral projective variety.
In our argument the upper bound follows from Lemma~\ref{sections}.
Frobenius gives the lower bound through \eqref{oneway} in
characteristic zero and \eqref{twoway} in characteristic \(p\).

One can see the distinction in the Okounkov body of a big line
bundle on a complex projective variety. Fix an admissible flag
and let \(\Gamma_m\) be the set of valuation vectors of nonzero
sections of \(mL\). By \cite[Lemma~1.4 and Theorem~2.3]{LM},
\[
    \#\Gamma_m=h^0(X,mL),\qquad
    \Gamma_m\subseteq m\Delta(L)\cap\ZZ^d,\qquad
    \vol_{\RR^d}\Delta(L)=\vol(L)/d! .
\]
Counting all the lattice points in \(m\Delta(L)\) gives the upper
bound at once \cite[\S2]{Davenport}. The lower bound says that
only \(O(m^{d-1})\) of these points are missing from \(\Gamma_m\).

\section{Generic lengths on proper schemes}\label{proper}

To complete the proof of Theorem~\ref{real} we must account for
the generic length of \(\FF\) along each top-dimensional component
of its support.
Li \cite[\S\S3--4]{Li} studies the passage to the reduction for
powers of a fixed line bundle. We need a comparison uniform over
all line bundles, before taking any limit.

A filtration of \(\FF\) by powers of the nilradical gives an upper
bound for \(h^i(X,\FF(D))\) by a sum of cohomology dimensions on
the reduction. For fixed divisor directions on projective schemes,
an upper estimate in terms of generic lengths is given in
\cite[Lemma~3.2.3]{BGJK}. To obtain an equality up to lower order, one has to
account for the connecting maps. We use a retraction as in
Li \cite[Lemma~3.2]{Li} to put the \emph{whole} sheaf on a reduced
projective model. On that model we use the filtration to
bound regularity, and compare the resulting sheaf with a free
sheaf of the same rank.

\begin{prop}[Comparison by generic lengths]\label{length}
Let \(X\) be a proper scheme over an algebraically closed field
\(k\), and let \(\FF\) be a coherent sheaf on \(X\) with
\(d=\dim\Supp\FF>0\). Fix a norm on \(N^1(X)_{\RR}\).
For each generic point \(\eta\) of a
\(d\)-dimensional irreducible component of \(\Supp\FF\), put
\[
      \ell_\eta=\operatorname{length}_{\OO_{X,\eta}}\FF_\eta
\]
and choose an integral projective birational model
\(g_\eta\colon Y_\eta\to\overline{\{\eta\}}_{\red}\).
For a line bundle \(D\) on \(X\), denote its pullback to \(Y_\eta\)
by \(D_\eta\). Then, uniformly over all line bundles \(D\) and all \(i\),
\begin{equation}\label{cycle}
     h^i(X,\FF(D))=\sum_\eta\ell_\eta\,h^i(Y_\eta,D_\eta)
                         +O\big((1+\norm{[D]})^{d-1}\big).
\end{equation}
\end{prop}

\begin{proof}
Such models exist by Chow's lemma \cite[Tag~0200]{Stacks}.
We prove \eqref{cycle} together with the bound
\(h^i(X,\FF(D))=O\big((1+\norm{[D]})^d\big)\) by induction on \(d\),
the bound being clear in dimension zero. Pullback along any fixed
morphism of proper schemes induces a linear map on numerical spaces
by the degree formula on curves. In particular
\(\norm{[D_\eta]}\le C\norm{[D]}\). We may replace \(X\) by the
subscheme defined by the annihilator of \(\FF\), since this leaves
the lengths \(\ell_\eta\) unchanged.

Fix \(\eta\) and write \(Y=Y_\eta\). We seek a thickening of
\(Y\) which agrees with \(X\) near \(\eta\) and admits a finite
retraction onto \(Y\). Choose an affine neighbourhood
\(U\) of \(\eta\) meeting no other component, with \(U_{\red}\)
smooth and identified with an open set of \(Y\). Formal smoothness
lifts the identity of \(\OO(U_{\red})\) through the nilpotent
quotient \(\OO(U)\to\OO(U_{\red})\), giving a retraction
\(U\to U_{\red}\). Take the scheme-theoretic closure \(W_\eta\)
in \(X\times Y\) of the graph of the resulting map \(U\to Y\).
We obtain
\[
            X\xleftarrow{\ f_\eta\ } W_\eta
                              \xrightarrow{\ \pi\ } Y .
\]
Over \(U\) the graph was already closed, so \(f_\eta\) is an
isomorphism there, including the nilpotent structure. To identify
the reduction, observe that on \(U_{\red}\) the same graph is
an open dense subset of the graph of \(Y\to X\). The latter is
closed and reduced, so it is precisely \((W_\eta)_{\red}\). Thus
\(\pi\) restricts to an isomorphism on the reduction. Being proper
with finite fibres, it is finite.

The map \(f\colon W=\coprod_\eta W_\eta\to X\) is an isomorphism
near all the top-dimensional generic points. The kernel and
cokernel of \(\FF\to f_*f^*\FF\) and the higher direct images
\(R^j f_*f^*\FF\), \(j>0\), are supported in smaller dimension.
By induction their cohomology after twisting by \(D\) is
\(O\big((1+\norm{[D]})^{d-1}\big)\). By the projection formula the Leray spectral
sequence takes the form
\[
  E_2^{a,b}=H^a\bigl(X,(R^b f_*f^*\FF)(D)\bigr)
     \ \Longrightarrow\ H^{a+b}\bigl(W,f^*(\FF(D))\bigr).
\]
Thus the same bound holds for the total dimension of the positive
rows and, by the estimates on the kernel and cokernel, for
\(\big|\dim E_2^{i,0}-h^i(X,\FF(D))\big|\). The positive rows
account both for the images of all differentials entering the
bottom row and for all the other graded pieces of the abutment
in degree \(i\). As no differential leaves the bottom row, we obtain
\begin{equation}\label{modification}
       h^i(X,\FF(D))=h^i(W,f^*(\FF(D)))+O\big((1+\norm{[D]})^{d-1}\big).
\end{equation}

On \(W_\eta\) write \(M=f_\eta^*\FF\) and
\(T=f_\eta^*D-\pi^*D_\eta\). The restriction of \(T\) to \(Y\)
is trivial. Since \(\pi\) is finite the contribution of \(W_\eta\)
in \eqref{modification} equals
\[
        h^i(Y,\EE_T(D_\eta)),\qquad \EE_T=\pi_*(M(T)).
\]
If \(\II\) denotes the nilradical of \(W_\eta\), the filtration
by the \(\II^aM(T)\) induces one on \(\EE_T\) with factors
\[
                  \II^aM/\II^{a+1}M
\]
viewed as sheaves on \(Y\). Indeed, \(\pi_*\) is exact and the factors
are killed by \(\II\), so twisting them by \(T\) has no effect.

At \(\eta\) the ring \(A=\OO_{X,\eta}\) is Artinian local, with
maximal ideal \(\mathfrak m\) and residue field \(K=k(Y)\).
Since \(f_\eta\) is an isomorphism near \(\eta\), the filtration
there is the \(\mathfrak m\)-adic filtration of \(\FF_\eta\).
The ranks of the factors on \(Y\) are the dimensions of its
successive quotients over \(K\). Thus
\[
   \rk\EE_T
     =\sum_{a\ge0}\dim_K
          \frac{\mathfrak m^a\FF_\eta}{\mathfrak m^{a+1}\FF_\eta}
     =\operatorname{length}_A\FF_\eta=\ell_\eta .
\]
Applying \eqref{bounded} to \(\EE_T\) on each \(Y\) proves
\eqref{cycle}. The growth bound now follows from the projective
case, completing the induction.
\end{proof}

For comparison with \cite[Theorem~3.8, version~1]{Li}, observe
that the lengths in \eqref{cycle} are taken before reduction.
For example, the structure sheaf of \(\PP^d_{k[\epsilon]/(\epsilon^2)}\)
has generic length two, although it restricts to a line bundle on
the reduction. Both copies are visible in
\(h^0(\OO(m))=2\binom{m+d}{d}\) for \(m\ge0\). A second point is
that the sum in \eqref{cycle} precedes passage to the limsup.
We shall see in \S\ref{examples} why this matters even on smooth
schemes.

\pdfbookmark[2]{Completion of the proof of Theorem C}{finishC}
\begin{proof}[Completion of the proof of Theorem~\ref{real}]
Extend the ground field to an algebraic closure. This preserves
cohomology dimensions and support dimension. Take the components
and lengths in \eqref{cycle}
\emph{after} this extension, which allows in particular for
inseparability. If \(x_\eta\) denotes the pullback of a numerical
class \(x\) to \(Y_\eta\), the required functions are
\[
                B_i(x)=\sum_\eta\ell_\eta\,B_{i,Y_\eta}(x_\eta),
\]
where the functions on the right are those of the structure
sheaves. The comparison \eqref{cycle} and the projective case of
\S\ref{numerical} now give all the assertions of Theorem~\ref{real}.
\end{proof}

\section{Periodicity and oscillation in positive characteristic}\label{examples}

In characteristic \(p\) the values of \(B_i\) between \([L]\) and
\(p[L]\) determine its restriction to the whole ray. After
normalization they give one full period of the function in
Theorem~\ref{pos}.

\pdfbookmark[2]{Proof of the asymptotic formula in Theorem B}{proofB}
\begin{proof}[Proof of the asymptotic formula in Theorem~\ref{pos}]
In dimension zero the assertion is immediate. For \(d>0\), in the
notation of Theorem~\ref{real}(ii), set
\[
            P_i(t,x)=p^{-td}B_i(p^t x).
\]
Since \(B_i(px)=p^dB_i(x)\), this locally Lipschitz function has
period one in \(t\). For \(R\ge1\) and \([D]/R\) in a fixed
compact set, \eqref{both} gives
\begin{equation}\label{phase}
     \frac{h^i(X,\FF(D))}{R^d}=P_i(\log_p R,[D]/R)+O(R^{-1}).
\end{equation}
Taking \(\FF=\OO_X\), \(D=mL\) and \(R=m\) gives the asserted
formula with
\[
            P_i(t)=P_i(t,[L])=p^{-td}B_i(p^t[L]).\qedhere
\]
\end{proof}

For any \(\FF\), the sequence \(h^i(X,\FF(mL))/m^d\) converges
if and only if
\(B_i(c[L])=c^d B_i([L])\) for every real \(c>0\).

More generally, if \([D_m]/m\to x\), the simultaneous accumulation
points of the normalized dimensions are exactly
\[
       \big\{(P_0(t,x),\ldots,P_d(t,x)) : t\in\RR/\ZZ\big\}.
\]
Along a subsequence one restricts \(t\) to the accumulation points
of \(\log_p m\) modulo one on that subsequence. In a single degree
the full set is a closed interval.

Even when the interval has positive length there is a logarithmic mean,
\[
 \lim_{M\to\infty}\frac1{\log M}
        \sum_{m=1}^M\frac{h^i(X,\FF(mL))}{m^{d+1}}
       =\int_0^1 P_i(t,[L])\,dt .
\]
By \eqref{phase} and Lipschitz continuity, the function
\(P_i(\log_p u,[L])/u\) differs from the \(m\)-th summand by
\(O(m^{-2})\) on \([m,m+1]\). Integrate and set \(t=\log_p u\).

\subsection*{Oscillation on the incidence variety}
To complete the proof of Theorem~\ref{pos}, consider the incidence
variety in characteristic \(p>0\),
\[
  X=\{x_0 y_0+x_1 y_1+x_2 y_2=0\}\subset\PP^2\times\PP^2,
       \qquad L=\OO_X(1,-1),\quad H=\OO_X(1,1).
\]
It is a smooth threefold with \(K_X=-2H\). The bundle \(L\) has
no sections in any positive power. To obtain a big bundle we shall
include the twists \(tL+jH\) for \(0\le j\le 2t\) in a single
linear series. Namely, in the convention of one-dimensional
quotients, put
\[
 \pi\colon Y=\PP_X(\OO_X\oplus\OO_X(H))\longrightarrow X,\qquad
 \xi=\OO_Y(1),\qquad M=2\xi+\pi^*L .
\]
This is a smooth Fano fourfold. In fact \(-K_Y=2\xi+\pi^*H\)
is ample, since global generation of the defining bundle embeds
\(Y\) over \(X\) in \(X\times\PP^b\) with \(\xi\) induced from
the second factor. For \(t\ge0\),
\begin{equation}\label{bundle}
       H^i(Y,tM)=\bigoplus_{j=0}^{2t}H^i(X,tL+jH).
\end{equation}

The summands with \(j\ge t\) account for all the sections and
those with \(j<t\) for all the higher cohomology. Indeed, the
hypersurface sequence gives these vanishings, as well as
\(H^3(X,tL+jH)=0\) for \(j\ge0\) and
\[
       \chi(X,tL+jH)=(j+1)((j+1)^2-t^2).
\]
Consequently
\begin{align*}
 h^0(Y,tM)&=\sum_{r=t+1}^{2t+1}r(r^2-t^2)
                          =\tfrac94 t^4+O(t^3),\\
 h^1(Y,tM)-h^2(Y,tM)&=\sum_{r=1}^t r(t^2-r^2)
                          =\tfrac14 t^2(t^2-1).
\end{align*}
In particular \(M\) is big, with volume \(54\). On \(X\) itself
we have \(h^1(X,tL)-h^2(X,tL)=t^2-1\) for \(t\ge1\).
It remains to see what happens to the second cohomology when we
sum over the twists in \eqref{bundle}.

Write
\[
         F(x)=B_{2,X}(x[L]),\qquad G(x)=B_{2,Y}(x[M])
              \qquad(x\ge0).
\]
The two periodic functions of Theorem~\ref{pos} in degree two
are \(p^{-3s}F(p^s)\) and \(p^{-4s}G(p^s)\), respectively.

\begin{prop}\label{profiles}
For every \(q=p^e\), \(e\ge1\), one has
\(h^2(X,qL)=h^2(Y,qM)=0\). In particular \(F(1)=G(1)=0\).
For \(0\le x\le1\),
\begin{equation}\label{interval}
 \begin{aligned}
 F(1+x)&=3F(x)+\frac{x(1-x)}2,\\
 G(1+x)&=3G(x)+\left(\frac{x(1-x)}2\right)^2 .
 \end{aligned}
\end{equation}
\end{prop}

Taking \(x=1/3\) and using \(F(x),G(x)\ge0\) gives
\[
 \limsup_{m\to\infty}\frac{h^2(X,mL)}{m^3}\ge\frac{3}{64},
 \qquad
 \limsup_{m\to\infty}\frac{h^2(Y,mM)}{m^4}\ge\frac{1}{256}.
\]
Indeed, \(m=\lfloor 4q/3\rfloor\) gives the limits
\(F(4/3)/(4/3)^3\) and \(G(4/3)/(4/3)^4\).
Since \(F(1)=G(1)=0\), both sequences oscillate. The Euler
characteristic calculations above give oscillation in degree one
as well. It remains to prove Proposition~\ref{profiles}.

In characteristic two \eqref{interval} determines an entire period
(Figure~\ref{graphs}). The values at dyadic rationals in
\([1,2]\) follow successively by scaling and \eqref{interval},
and continuity gives the rest. For instance, since \(4/3=4(1/3)\),
the two normalized limits at \(4/3\) in this characteristic are
\(3/61\) and \(1/253\).

\begin{figure}[!htbp]
\centering
\PeriodSamples
\begin{tikzpicture}[x=5.65cm,y=2.95cm,font=\footnotesize]
  \foreach \offset/\toplabel/\midlabel/\formula in
    {0/{0.05}/{0.025}/{2^{-3s}F(2^s)},7.5/{0.004}/{0.002}/{2^{-4s}G(2^s)}}{
    \begin{scope}[xshift=\offset cm]
      \draw[thin,black!22] (0,.5)--(1,.5) (0,1)--(1,1) (.5,0)--(.5,1.04);
      \draw[thin] (0,1.06)--(0,0)--(1,0);
      \node[left] at (0,1) {\(\toplabel\)};
      \node[left] at (0,.5) {\(\midlabel\)};
      \node[above] at (.5,1.07) {\(\formula\)};
      \foreach \t in {0,0.5,1}{
        \draw[thin] (\t,0)--++(0,-.025) node[below] {\(\t\)};
      }
    \end{scope}
  }
  \draw[ink,line width=.85pt,line join=round] plot coordinates {\Xpoints};
  \begin{scope}[xshift=7.5cm]
    \draw[ink,line width=.85pt,line join=round] plot coordinates {\Ypoints};
  \end{scope}
\end{tikzpicture}
\caption{One period in characteristic two for the threefold (left)
and the fourfold (right). The graphs join the values at
\(s=\log_2(n/256)\), \(256\le n\le512\), computed from
\eqref{interval} and scaling.}\label{graphs}
\end{figure}

\subsection*{The cohomology calculation}
Serre duality and interchange of the factors pair
\(H^1(X,tL-H)\) with \(H^2(X,tL-H)\). We therefore centre
the twists at \(-H=\tfrac12 K_X\) and put
\[
       h(t,j)=h^2(X,tL+(j-1)H) \qquad(t,j\ge0).
\]
Thus \(h(t,0)\) differs from \(h^2(X,tL)\) by \(O(t^2)\) for
\(t\ge1\), and \(h(0,j)=0\). For the fourfold the shift must be
kept in the summation.

For line bundle cohomology on this flag variety see Griffith's
vanishing regions \cite{Griffith}, Donkin's character formulas
\cite{Donkin} and Liu's filtrations \cite{Liu}.
The following recursion is a specialization of the character
formula of Gao and Raicu \cite{GR}, as we explain in
Remark~\ref{characters}. We give a direct proof.

\begin{lem}\label{rec}
Let \(q=p^e\), \(e\ge1\), and \(0\le u<q\). For every \(j\ge0\),
\begin{equation}\label{recursion}
 h(q+u,j)-3h(u,j)=
 \begin{cases}
  \dfrac{(u-j)(q-u-j)(q-2j)}{2},&0\le j<\min(u,q-u),\\[4pt]
  0,&j\ge\min(u,q-u).
 \end{cases}
\end{equation}
\end{lem}

\begin{proof}
Let \(S_a\) denote ternary forms of degree \(a\), zero for \(a<0\).
For \(t\ge1\) the hypersurface sequence identifies the cohomology
group in question with the cokernel of multiplication by the
incidence equation. By duality on \(\PP^2\) the map is
\begin{equation}\label{ambient}
     S_{t+j-2}\otimes S_{t-j-1}^*
          \longrightarrow S_{t+j-1}\otimes S_{t-j-2}^* .
\end{equation}
In the monomial basis on the first factor and the dual monomial
basis on the second, each term of the incidence equation transfers
one unit of the corresponding exponent from the second factor to
the first, with coefficient one. Separate the map according to the
sum of the two exponent vectors, say \((A-1,B-1,C-1)\). The block
is multiplication by \(x+y+z\) in
\(k[x,y,z]/(x^A,y^B,z^C)\), as in
\cite[\S2.5]{KMRR}. Eliminating \(z\) gives
\begin{equation}\label{blocks}
 h(t,j)=\sum_{\substack{A+B+C=2t\\ A,B,C\ge1}}
        \dim_k\big(k[x,y]/(x^A,y^B,(x+y)^C)\big)_{t+j-1}.
\end{equation}
Here \(k\) is the ground field and the triples are ordered.
If the target of \eqref{ambient} vanishes, the degree \(t+j-1\)
exceeds the last degree \(2t-3\) of the ternary quotient.

Take \(t=q+u\), put \(n=t+j-1\) and write \(z=x+y\) in
\(k[x,y]\). For each triple let
\[
       P=(A-q)_++(B-q)_++(C-q)_+,\qquad
       N=(q-A)_++(q-B)_++(q-C)_+,
\]
where \(a_+=\max(a,0)\). We claim that the contribution of the
triple is
\begin{equation}\label{common}
        (u-j-P)_+=(q-u-j-N)_+
\end{equation}
together with one smaller block if precisely two exponents exceed
\(q\). The equality follows from \(P-N=2u-q\). The three linear
forms may be permuted up to nonzero scalars.

Suppose first that \(A>q\) and \(B,C\le q\). Then \(x^A\) is
redundant since \(x^q=z^q-y^q\). The quotient by \(y^B,z^C\)
in degree \(n\) has dimension \((B+C-1-n)_+\), as asserted.

If \(A=q+a,\ B=q+b\) with \(a,b>0\) and \(C\le q\), work
modulo \(z^C\). Here \(x^q=-y^q\) and \(y\) is a nonzerodivisor.
Thus the ideal of the other two powers is \(y^q(x^a,y^b)\).
The contribution in degree \(n\) is the sum of
\[
  \dim_k\big(k[x,y]/(z^C,y^q)\big)_n
   \quad\text{and}\quad
  \dim_k\big(k[x,y]/(z^C,x^a,y^b)\big)_{n-q}.
\]
The first is \((q+C-1-n)_+\), again \eqref{common}. The second
is the block \((a,b,C)\) of \(h(u,j)\), since \(a+b+C=2u\).
Every nonzero block of \(h(u,j)\) has all three exponents less
than \(q\), for otherwise the other two powers alone kill degree
\(u+j-1\). Hence these smaller blocks account for exactly
\(3h(u,j)\), one copy for each choice of the two large exponents.

It remains to check \eqref{common} when all three exponents are
on the same side of \(q\). Consider the map to binary forms of
degree \(n\) given by the three generators. In both cases each
exponent is at most \(t\), and the source dimension exceeds the
target dimension by \(2j\). We need only compute up to and
including the first degree in which the cokernel vanishes.

If \(A,B,C\le q\), the relation
\[
                 (x^{q-A},y^{q-B},-z^{q-C})
\]
has degree \(q\) and relatively prime entries. Every relation
of degree \(n<2t-q\) is a multiple of it. Indeed, the cross
product with a second relation would be a polynomial multiple
of \((x^A,y^B,z^C)\), since these entries too have no common
factor. The multiplier would have degree \(n+q-2t<0\).
The relations are therefore proportional, and primitivity of the
displayed relation makes the proportionality factor a polynomial.
Thus for \(0\le j\le u\) the kernel has dimension \(u+j\), giving
cokernel dimension \(u-j\).

If \(A,B,C>q\), write them as \(q+a,q+b,q+c\). For \(n<2q\)
a relation with coefficients \(f,g,h\) is equivalent to
\[
                 x^a f=y^b g=-z^c h .
\]
Indeed \(z^q=x^q+y^q\), and the first relation between \(x^q\)
and \(y^q\) has degree \(2q\). The common form is divisible by
\(x^ay^bz^c\), of degree \(2u-q\). Thus for \(0\le j\le q-u\)
the kernel has dimension \(q-u+j\), giving cokernel dimension
\(q-u-j\). This proves the claim in all cases.

Finally, put \(r=|q-2u|\), \(w=(\min(u,q-u)-j)_+\). For each triple
\eqref{common} is \((w-l)_+\) for \(l=\min(P,N)\).
For \(w>0\) there are \(\binom{r+2}{2}\) triples with \(l=0\),
by distributing \(r\) units on one side of \(q\). For \(0<l<w\)
the three differences from \(q\) have both signs. There are six
possibilities with one difference zero and
\(3(P-1)+3(N-1)\) with none zero, in all \(3(r+2l)\).
All deficits are less than \(q\) in this count. Summing gives
\[
    \binom{r+2}{2}w+3\sum_{l=1}^{w-1}(r+2l)(w-l)
            =\tfrac12 w(r+w)(r+2w),
\]
which is the right side of \eqref{recursion}.
\end{proof}

\pdfbookmark[2]{Proof of Proposition 5.1 and conclusion of Theorem B}{finishB}
\begin{proof}[Proof of Proposition~\ref{profiles}]
Put \(g(t)=h^2(Y,tM)\). By \eqref{bundle} and \eqref{ambient},
\(g(t)=\sum_{j\ge1}h(t,j)\). Taking \(u=0\) in
\eqref{recursion} gives all the asserted vanishings.
For \(0<u<q\), put \(c_j=(u-j)(q-u-j)\). In the first range
of \eqref{recursion} the cubic on the right can be written
\[
           \tfrac14 c_j(c_{j-1}-c_{j+1}).
\]
Since \(c_{\min(u,q-u)}=0\), summing from \(j=1\) leaves only
the first product. We obtain the two identities
\begin{align*}
 h(q+u,0)-3h(u,0)&=\tfrac12 uq(q-u),\\
 g(q+u)-3g(u)&=\tfrac14 u(u-1)(q-u)(q-u-1).
\end{align*}
For \(0<x<1\) take \(u=\lfloor qx\rfloor\), divide by \(q^3\)
and \(q^4\), respectively, and let \(q=p^e\to\infty\).
Theorem~\ref{real} gives \eqref{interval}, since the fixed
twist \(-H\) disappears in the first limit. Continuity supplies
the endpoints. This completes the proof of Theorem~\ref{pos}.
\end{proof}

\begin{rem}[Comparison with the character formulas]\label{characters}
Already the Weyl module quotient in
\cite[Theorem~3.1(1)]{Liu} gives the positive contribution
\(p(p-1)Q^3/2\) at \(t=(p+1)Q,\ j=0\), for \(Q\) a positive
power of \(p\). In Liu's notation take \(m=n=t-1\), \(a=1\),
\(p^d=pQ\) and \(r=s=Q-1\).

The full formula \eqref{recursion} follows by taking dimensions
in the character recursion of Gao and Raicu
\cite[Theorems~1.3 and~1.7]{GR}. In their notation the indices for
\(h(t,j)\) are \(d'=t-j-1,\ e'=t+j-1\). In the first range of
\eqref{recursion} they satisfy \(q\le d'\le e'\le 2q-2\).
With leading digit one, the first term of \cite[(1.10)]{GR} has
dimension \(3h(u,j)\) and the last vanishes. The middle term is
the truncated Schur character with indices
\((2q+u+j-2,u-j-1)\), which by \cite[Lemma~5.2]{GR} is the
ordinary character of partition \((q-2j-2,q-u-j-1)\) on the
\(\mathrm{SL}_3\) torus. Its dimension is exactly the cubic in
\eqref{recursion}. In the second range the vanishing branch
applies to both terms on the left whenever their first index is
positive. When the first index is nonpositive, including the case
of second bidegree \(-2\), vanishing follows from \eqref{ambient}.
This also takes care of the smaller term when \(j=u-1\).
\end{rem}

\subsection*{Sums over components}
Even for a disjoint union of smooth projective varieties of the
same dimension, the limsup of the normalized cohomology can be
strictly smaller than the sum of the limsups.

Indeed let \(P(t)=p^{-3t}F(p^t)\) for the incidence threefold.
The complement of its maximum set is a nonempty open subset of
\(\RR/\ZZ\). Since the \(\log_p k\) for positive integers \(k\)
are dense modulo one, finitely many translates of this open set
cover the circle. Choose the corresponding \(k_1,\ldots,k_b\)
so that \(P(t+\log_p k_j)\) have no common point of maximum.
On the disjoint union of \(b\) copies of \(X\) take the line
bundle restricting to \(k_jL\) on the \(j\)-th copy. By
\eqref{phase} its normalized second cohomology has limsup
\[
      \max_{t\in\RR/\ZZ}\sum_j k_j^3 P(t+\log_p k_j)
          \ <\ \sum_j k_j^3\max_{t\in\RR/\ZZ}P(t).
\]

The same exponent is used on every component in \eqref{cycle}.
Thus in positive characteristic one must maximize the weighted
sum of the periodic functions at a common point of the circle.
The limsup equals the weighted sum of the component limsups
precisely when these functions attain their maxima simultaneously.
In degree zero in every characteristic, and in all degrees in
characteristic zero, convergence makes the interchange automatic.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}